\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.15in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdfauthor={Sidhartha Mani and Pranjal Mittal},pdftitle={Beyond the Square-Root Barrier: Sharp Coefficient Inequalities and Extremal Rooted Forests}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}

\newcommand{\E}{\mathbb E}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\repo}{https://github.com/cosecantai/upper-matching-conjecture}
\title[Beyond the square-root barrier]{Beyond the Square-Root Barrier: Sharp Coefficient Inequalities and Extremal Rooted Forests}
\author{Sidhartha Mani}
\author{Pranjal Mittal}
\address{Coresource AI, Inc., San Francisco, CA, USA}
\email[S. Mani]{sid@coresource.ai}
\email[P. Mittal]{pranjal@coresource.ai}


\begin{document}
\begin{abstract}
We extend Hoeffding's convex-order theorem for Poisson binomial
distributions to every order $2\le m\le n$. Fix the first $m-1$ moments
of a sum $S$ of $n$ independent Bernoulli variables. We characterize the
unique pair of laws that give sharp lower and upper bounds on $\E f(S)$
simultaneously for all functions with nonnegative $m$th forward differences.
For $m=2$ the upper law is binomial.

The same two multisets of success probabilities extremize every elementary
symmetric function and every consecutive ratio. A nonnegative expansion
of the coefficient gaps yields the probability comparison. Applied to
Laplacian spectra, the result shows that among triangle-free $d$-regular
graphs on $2dr$ vertices, $r$ copies of $K_{d,d}$ minimize the number of
rooted spanning forests with each prescribed number of edges. We extend
this comparison to all degrees and girths for which the Moore bound is
attained. A separate Fourier argument removes the square-root loss at
large variance when the difference of logarithmic derivatives has a
positive rational representation of bounded degree.
\end{abstract}
\maketitle

\section{Introduction}

Among sums of $n$ independent Bernoulli variables of given mean, the
binomial law maximizes the expectation of every convex function~\cite{Hoeffding}.
What if we also fix the variance? We show that a single pair of laws gives
sharp bounds for every function with nonnegative third forward differences.
Corollary~\ref{cor:bernoulli} extends this comparison to higher orders. The proof uses products of linear factors,
which arise also in the enumeration of rooted forests.

\subsection*{An application to rooted forests}
A spanning forest of a finite simple graph $G$ is a cycle-free spanning subgraph.
We distinguish one vertex in each component as its root, including the unique
vertex of each isolated component. Let $R_k(G)$ count these rooted spanning
forests with $k$ edges. A forest with component sizes $s_1,\ldots,s_{n-k}$
contributes $\prod_i s_i$ to this count.

\begin{theorem}\label{thm:forest}
Let $d,r\ge1$ be integers, let $G$ be a triangle-free $d$-regular graph on
$n=2dr$ vertices and put $H=rK_{d,d}$. Then
\begin{equation}\label{eq:forest}
 R_k(G)\ \ge\ R_k(H)
 =[z^k](1+dz)^{n-2r}(1+2dz)^r \qquad (0\le k\le n).
\end{equation}
The counts agree for $k\le\min(3,n)$. If $G\not\cong H$, the ratio
$R_k(G)/R_k(H)$ increases strictly at every step from $k=3$ up to $k=n-r$,
whenever this range is nonempty. In particular, the inequality is strict for
$4\le k\le n-r$.
\end{theorem}

For example, the hexagonal prism and $2K_{3,3}$ are triangle-free cubic graphs
on twelve vertices. They have the same first four counts, starting with the empty
forest. At four edges the prism has $32\,910$ rooted forests and $2K_{3,3}$
has $32\,886$. The gap is twice the difference in their four-cycle counts.
Section~\ref{sec:moore} proves the corresponding result at higher girth, with
the Petersen and Heawood graphs among the extremizers.

\subsection*{Two routes to coefficient comparison}
Sections~\ref{sec:moment} and~\ref{sec:shift} use the first few coefficients
of a product to identify two extremal multisets of factors. This gives exact
inequalities even at the ends of the coefficient range. Independently,
Section~\ref{sec:fourier} extends the Fourier argument of Mani and
Mittal~\cite{MM} from upper matching to products with a suitable difference
of logarithmic derivatives. It retains arbitrarily small gaps at large
variance. Section~\ref{sec:link} applies this criterion to rooted forests.

\section{Extremizers at fixed power sums}\label{sec:moment}

Write $P_x(z)=\prod_{i=1}^n(1+x_i z)=\sum_k e_k(x)z^k$. We set $e_0=1$
and take coefficients outside the degree range to be zero. Define
\[
 \rho_j(x)=\frac{e_{j+1}(x)}{e_j(x)}\quad (0\le j<n),
 \qquad \text{with the convention } 0/0=0.
\]
Let $B>0$ and $2\le m\le n$. For fixed real numbers $s_1,\ldots,s_{m-1}$,
suppose that
\[
 \mathcal X=\left\{x\in[0,B]^n:\ \sum_{i=1}^n x_i^j=s_j
     \text{ for } 1\le j<m\right\}
\]
is nonempty. We identify vectors that differ by a permutation. Newton's identities
show that these constraints are equivalent to fixing $e_1,\ldots,e_{m-1}$.

Select $m$ entries of $x$, respecting multiplicities, and order them as
$a_1\le\cdots\le a_m$. Set $a_0=0$ and $a_{m+1}=B$. Call the selection
\emph{lowering} if $a_i<a_{i+1}$ for every even $i$ in $0\le i\le m$,
and \emph{raising} if this holds for every odd $i$ in that range.
For example, a lowering selection for $m=4$ has
$0<a_1\le a_2<a_3\le a_4<B$.

\begin{theorem}\label{thm:moment}
There is exactly one multiset $u\in\mathcal X$ with no lowering selection,
and exactly one $v\in\mathcal X$ with no raising selection. For every
$x\in\mathcal X$,
\begin{align}
 e_k(u)&\le e_k(x)\le e_k(v) &&(0\le k\le n),\label{eq:coeff}\\
 \rho_j(u)&\le \rho_j(x)\le \rho_j(v) &&(0\le j<n).\label{eq:ratio}
\end{align}
If $x\ne u$ and $k\ge m$ with $e_k(x)>0$, then $e_k(x)>e_k(u)$ and
$\rho_{k-1}(x)>\rho_{k-1}(u)$. The analogous strict upper bounds hold
when $x\ne v$, $k\ge m$ and $e_k(v)>0$.
\end{theorem}

\subsection*{Related results}
For the first free coefficient, Meguerditchian~\cite{Meg} and Lien and Schabert~\cite[Theorem~2.12]{LS}
describe extrema of this coefficient by alternating multiplicities on
hyperbolic slices and their strata. Here all roots must lie in a given closed interval.
On the nonnegative orthant, Ursell~\cite{Ursell} described the boundary of
the image of the power-sum map. Its points have unique preimages with
alternating multiplicities~\cite[Theorem~2.4]{ABDR}. Bik, Czapli\'nski and
Wageringel~\cite[Theorem~2.1]{BCW} prove the corresponding statement on the
cube $[-1,1]^n$ for the first three power sums. These results concern the
next power sum only. Rukhin~\cite{Rukhin} gives sharp bounds on one
elementary symmetric function in terms of the preceding ones, without an
interval constraint. For $m=2$ the comparison of all coefficients follows
from Schur-concavity, and of all ratios from the concavity of
$e_{k+1}/e_k$ due to Marcus and Lopes~\cite{ML}.
Kova\v{c}ec, Kuhlmann and Riener~\cite[Theorem~2]{KKR} study
linear combinations of elementary symmetric functions with prescribed
initial coefficients. Mattner~\cite[Theorem~1.2]{Mattner} proves that on
a box with $m-1$ prescribed power sums a symmetric multi-affine objective
attains its maximum with at most $m-1$ distinct interior coordinates.
Our question concerns a common optimizer for all coefficients and consecutive
ratios, and the expansion of the whole difference in Section~\ref{sec:shift}.

\subsection*{A perturbation}
Suppose $a_1,\ldots,a_m$ is a lowering or raising selection.
Put $\eta=-1$ for lowering and $\eta=1$ for raising. For sufficiently small
$\epsilon>0$, all $m$ roots of
\[
 U_\epsilon(t)=\prod_{i=1}^m(t-a_i)+(-1)^m\eta\epsilon
\]
belong to $[0,B]$. To see this, choose a test point $t_i$ strictly between
$a_i$ and $a_{i+1}$ whenever the gap is positive. In a zero gap put
$t_i=a_i$. The selected strict gaps separate all zero gaps, so
$t_0<\cdots<t_m$. At a positive gap the sign of $U_\epsilon(t_i)$ is
$(-1)^{m-i}$ by continuity. At a zero gap it is the same sign because
$\eta=(-1)^i$ there. Thus every interval $(t_{i-1},t_i)$ contains a root.

Replacing the selected entries by these roots preserves the first $m-1$
elementary symmetric functions of the selection. If $x'$ is the new vector
and $W(z)=\sum_\ell w_\ell z^\ell$ is the product over the unselected
coordinates, we have $x'\in\mathcal X$ and
\begin{equation}\label{eq:move}
 P_{x'}(z)=P_x(z)+\eta\epsilon z^m W(z).
\end{equation}
In particular $e_m$ changes strictly in the indicated direction.

\subsection*{Uniqueness}
Every minimizer of $e_m$ has no lowering selection, and a minimizer exists
by compactness. Suppose $x,y\in\mathcal X$ are distinct multisets. Let
\[
 D(t)=\#\{i:x_i\le t\}-\#\{i:y_i\le t\}.
\]
For $0\le j\le m-2$, integrating each step function gives
\[
 \int_0^B t^j D(t)\,dt
   =\frac{\sum_i y_i^{j+1}-\sum_i x_i^{j+1}}{j+1}=0.
\]
Hence $D$ changes sign at least $m-1$ times, ignoring zero intervals.
Otherwise a polynomial with a simple root at each sign change and a suitable
overall sign would have degree at most $m-2$ and positive integral against $D$.
Choose $0<t_1<\cdots<t_m<B$ with alternating nonzero signs, away from the jumps.

Interchange $x$ and $y$ if necessary to have $D(t_1)<0$. Each transition
from a negative to a positive value supplies at least two entries of $x$
in $(t_i,t_{i+1}]$, since $D$ is integer valued. Take two from each such
interval. For odd $m$ take one more in $(t_m,B]$, possible since
$D(t_m)<0=D(B)$. These entries form a lowering selection in $x$.
Thus at most one multiset can lack such a selection.

For raising, orient the signs so that $D(t_1)>0$. Take one entry of $x$ in
$[0,t_1]$, two at each negative-to-positive transition and, for even $m$,
one in $(t_m,B]$. This is a raising selection. Existence follows by maximizing
$e_m$, proving both uniqueness assertions.

\subsection*{All coefficients and ratios}
To minimize $e_k$, choose among its minimizers one with the smallest $e_m$.
By \eqref{eq:move} any lowering selection would either decrease $e_k$ or
preserve it and decrease $e_m$. The chosen vector must therefore be $u$.
The same argument with both extrema reversed gives $v$. For strictness on
the lower side, a lowering selection has $m$ positive entries. If $e_k(x)>0$
and $k\ge m$, at least $k-m$ positive entries remain, so $w_{k-m}>0$.
For the upper side, a raising selection has at most one zero. If $e_k(x)>0$
the same strict improvement holds, and if $e_k(x)=0<e_k(v)$ the claim is immediate.

The functions $\rho_j$ are continuous even at a zero denominator. Indeed,
if $x_{(j+1)}$ is the $(j+1)$st largest coordinate, deleting the smallest
factor of each $(j+1)$-fold product gives
$e_{j+1}\le n x_{(j+1)}e_j$. This bound tends to zero for the quotient
as the vector approaches a point with fewer than $j$ positive entries.

For $j<m-1$ the ratio is fixed. For $j\ge m-1$, write $h=j-m$ and
$\prod_{i=1}^m(1+a_i z)=\sum_i b_i z^i$. Then
\begin{equation}\label{eq:minor}
 w_{h+1}e_j(x)-w_h e_{j+1}(x)
  =\sum_{i=0}^m b_i
    \bigl(w_{h+1}w_{h+m-i}-w_hw_{h+m-i+1}\bigr)\ge0.
\end{equation}
Indeed the $w_\ell$ are positive on their support with decreasing consecutive
ratios by Newton's inequalities. The inequality also holds for $h=-1$
with $w_{-1}=0$. If $e_{j+1}(x)>0$, the left side is strictly positive.
For $h=-1$ it equals $e_j(x)$. For $h\ge0$ the term $i=m-1$ is positive
since $b_{m-1}>0$, $w_{h+1}>0$ and $w_{h+1}^2>w_hw_{h+2}$.

By cross multiplication, \eqref{eq:move} and \eqref{eq:minor} show that
lowering decreases $\rho_j$ weakly and raising increases it weakly.
A zero denominator causes no difficulty since a lowering move preserves
the number of positive entries and a raising move can only increase it.
Breaking ties by $e_m$ as before proves \eqref{eq:ratio}. The strict part
of \eqref{eq:minor} proves the remaining assertions, with a zero starting
ratio on the upper side handled by direct comparison to $\rho_j(v)>0$
when $e_{j+1}(v)>0$. This proves Theorem~\ref{thm:moment}.
\hfill$\square$

\section{An expansion for the coefficient gaps}\label{sec:shift}

The perturbation controls the expansion of a difference at the negative
argument $-1/B$. This yields inequalities among the coefficient gaps at zero.

\begin{theorem}\label{thm:shift}
Use the notation of Theorem~\ref{thm:moment}. Take $(a,b)=(u,x)$ or
$(a,b)=(x,v)$, and set $\Delta_k=e_k(b)-e_k(a)$. There are unique
$c_0,\ldots,c_{n-m}\ge0$ such that
\begin{equation}\label{eq:shift}
 P_b(z)-P_a(z)=z^m\sum_{j=0}^{n-m}c_j(1+Bz)^j,\qquad
 \sum_{j=0}^{n-m}c_j=\Delta_m .
\end{equation}
Consequently for $0\le h\le n-m$,
\begin{equation}\label{eq:envelope}
 \Delta_h^*:=\frac{\Delta_{m+h}}{B^h}
   =\sum_{j=h}^{n-m}\binom jh c_j
   \ \le\ \binom{n-m}{h}\Delta_m .
\end{equation}
In particular $(h+1)\Delta^*_{h+1}\le(n-m-h)\Delta^*_h$ for $h<n-m$.
\end{theorem}

\begin{proof}
Fix $j$. For $y\in\mathcal X$, take the coefficient of $w^j$ in
\[
 \left.\frac{P_y(z)-\sum_{i=0}^{m-1}e_i(y)z^i}{z^m}
 \right|_{z=(w-1)/B}.
\]
This is a continuous function of $y$. Under a lowering move it decreases
by $\epsilon$ times the coefficient of $w^j$ in
\[
 W((w-1)/B)=\prod_{i\ \mathrm{unselected}}
       \left(1-\frac{y_i}B+\frac{y_i}B w\right).
\]
That coefficient is nonnegative. Among minimizers choose one minimizing
$e_m$. A lowering move would contradict one of these two minimality
conditions, so the chosen vector is $u$. Reversing the argument puts the
maximum at $v$. Subtracting proves the sign assertion in \eqref{eq:shift}
since all terms of degree less than $m$ agree. The substitution is invertible,
so the expansion is unique. Set $z=0$ after division by $z^m$ to obtain
the sum of the weights. The binomial theorem gives \eqref{eq:envelope},
and $(h+1)\binom j{h+1}=(j-h)\binom jh$ for $j\ge h$ gives the final bound.
\end{proof}

\subsection*{A higher-order extension of Hoeffding's comparison}
Let $S_p=\sum_{i=1}^n X_i$, where the $X_i$ are independent Bernoulli
variables with $\Pr(X_i=1)=p_i\in[0,1]$. The law of $S_p$ is called
Poisson binomial. For a function
$f$ on $\{0,\ldots,n\}$ put $\Delta f(j)=f(j+1)-f(j)$. We write
$S\le_{m\text{-}\mathrm{cx}} T$ if $\E f(S)\le\E f(T)$ for every $f$ with
$\Delta^m f(j)\ge0$ for $0\le j\le n-m$.

\begin{corollary}\label{cor:bernoulli}
Fix $2\le m\le n$ and prescribe feasible values of $\E S_p^j$ for
$1\le j<m$. There are unique multisets $p^-,p^+$ of $n$ success
probabilities such that both sums have the prescribed moments and
\[
 S_{p^-}\le_{m\text{-}\mathrm{cx}} S_p\le_{m\text{-}\mathrm{cx}} S_{p^+}
\]
for every admissible $p$. They are the multisets without a lowering or
a raising selection, respectively, in Theorem~\ref{thm:moment} with $B=1$.
If $\Delta^m f$ is everywhere positive, equality in either expectation
bound forces $p$ to be the corresponding extremal multiset.
\end{corollary}

\begin{proof}
The identity $\E\binom{S_p}{j}=e_j(p)$ follows by counting the $j$-subsets
of successful trials. Since $\binom{t}{j}$ has degree $j$ and nonzero leading
coefficient, the moment constraints are equivalent to fixing
$e_1(p),\ldots,e_{m-1}(p)$. Newton's identities give the power sums in
Theorem~\ref{thm:moment}.

The probability generating function is $\E w^{S_p}=P_p(w-1)$. For
$(a,b)=(p^-,p)$ or $(p,p^+)$, substitute $z=w-1$ into \eqref{eq:shift}.
Pairing the coefficients of $w^j(w-1)^m$ with $f$ gives $\Delta^m f(j)$,
hence
\begin{equation}\label{eq:convex}
 \E f(S_b)-\E f(S_a)=\sum_{j=0}^{n-m}c_j\Delta^m f(j).
\end{equation}
All weights are nonnegative. If their sum is zero, \eqref{eq:shift}
gives $P_a=P_b$. The roots determine the nonzero parameters and the
degree determines the number of zeros since $n$ is fixed. Thus $a\ne b$
forces at least one positive weight, proving the strict assertion.
Taking $f(t)=\binom{t}{m}$ gives $\Delta^m f=1$, so no other multiset can
attain either bound for all tests simultaneously.
\end{proof}

Conversely, prescribing $\Delta^m f$ arbitrarily by recursion shows that
the order inequalities imply $c_j\ge0$ for every $j$. Individual tests
may have ties, as all polynomials of degree less than $m$ do.

For $m=2$ and mean $\mu$, the selection criterion gives $p_i^+=\mu/n$
for all $i$, recovering Hoeffding's comparison~\cite{Hoeffding}. For $m=2$
the convex order follows majorization of the success probabilities, as
shown by Karlin and Novikoff~\cite{KN} and Gleser~\cite{Gleser}. The lower
list has $\lfloor\mu\rfloor$ ones, the fractional part of $\mu$ if nonzero
and zeros elsewhere.

For each fixed test function, Mattner~\cite[Theorem~1.1]{Mattner} gives
an optimizer with at most $m-1$ distinct interior probabilities. Here one
pair works for all $m$-convex tests. Discrete $s$-convex orders were
introduced by Denuit and Lef\`evre~\cite{DL}. The extrema over all laws on
$\{0,\ldots,n\}$ with the same moments~\cite{CDV} can differ from ours.

\subsection*{Three trials with fixed mean and variance}
Let $n=m=3$, $\E S=1$ and $\Var S=1/2$. Both
$p^-=(0,1/2,1/2)$ and $p^+=(1/6,1/6,2/3)$ meet the constraints.
The first admits no lowering selection and the second no raising selection.
Since $\binom S3$ indicates three successes, the corollary gives the
sharp bounds $0\le\Pr(S=3)\le (1/6)^2(2/3)=1/54$.
For arbitrary laws on $\{0,1,2,3\}$ with the same moments,
$3\Pr(S=3)\le\E\binom S2=1/4$. The law with masses $(1/6,3/4,0,1/12)$
attains $1/12$.

\subsection*{An example of the shifted expansion}
Take $B=4$, $m=2$ and four entries with sum eight. The minimizer
$a=(0,0,4,4)$ has no lowering selection. For $b=(1,1,3,3)$ we get $P_b-P_a=z^2(6+24z+9z^2)$.
Writing $w=1+4z$, the quotient becomes
$9/16+(78/16)w+(9/16)w^2$, exhibiting the three nonnegative weights.

\section{Rooted spanning forests}\label{sec:forest}

The coefficientwise order on Laplacian polynomials has been studied,
for example, for trees with given diameter by Ili\'c~\cite{Ilic}.
For regular graphs we use the spectral constraints arising from girth.
The counts here include a choice of root in each component. Bounds on the
total number of unrooted forests, such as those of Xu and Xu~\cite{XX}
for connected regular graphs, concern a different statistic.

Let $L_G$ be the combinatorial Laplacian of $G$ and let $\lambda(G)$ be
its eigenvalue multiset. The matrix--forest theorem~\cite{CS} gives
\begin{equation}\label{eq:matrix}
 \sum_{k=0}^n R_k(G)z^k=\det(I+zL_G)=P_{\lambda(G)}(z).
\end{equation}
For completeness, orient the edges arbitrarily and let $U$ be the signed
vertex-edge incidence matrix. Then $L_G=UU^\top$. Expanding principal minors
and applying Cauchy--Binet gives the coefficient of $z^k$ as a sum of squared
$k$-row, $k$-column minors of $U$. A cycle makes the corresponding columns
dependent. For a forest the minor is nonzero precisely when one row per
component is omitted. Indeed each tree needs exactly one fewer row than
vertices, and deleting its root row yields determinant $\pm1$ by successive
leaf removal. Thus the omitted rows choose the roots.

\begin{proof}[Proof of Theorem~\ref{thm:forest}]
If $n<4$ then $G=H=K_2$, so assume $n\ge4$. Write $L_G=dI-A$ with $A$ the adjacency matrix. All eigenvalues of $L_G$
belong to $[0,2d]$, since $\|A\|\le d$. The first three traces are
\[
 \tr L_G=nd,\qquad \tr L_G^2=n(d^2+d),\qquad
 \tr L_G^3=n(d^3+3d^2).
\]
Here $\tr A=0$, $\tr A^2=nd$ and $\tr A^3=0$ by triangle-freeness.
The same identities hold for $H$, whose Laplacian has spectrum
\[
  0\ \text{with multiplicity }r,\quad
  d\ \text{with multiplicity }n-2r,\quad
  2d\ \text{with multiplicity }r.
\]
This follows by separating the constant and zero-sum vectors on the two
sides of each block. A lowering selection for $m=4$ needs two distinct
values strictly between $0$ and $2d$. The spectrum of $H$ has at most one such value.
Thus Theorem~\ref{thm:moment} and \eqref{eq:matrix} give both comparisons.

To check strictness, the nullity of $L_G$ equals the number of connected
components, by its quadratic form. In each component the endpoints of an
edge have disjoint neighborhoods of size $d$, so there are at least $2d$
vertices. In case of equality the two neighborhoods partition the component
into independent sets, and regularity forces $K_{d,d}$. Thus a graph
cospectral with $H$ is isomorphic to $H$. Otherwise the rank of $L_G$
exceeds $n-r$ and strictness follows from Theorem~\ref{thm:moment}.
\end{proof}

For $k>n-r$, $R_k(H)=0$, and equality in \eqref{eq:forest} holds exactly
when $k$ exceeds the rank of $L_G$.

\begin{corollary}\label{cor:cycles}
Write $c_4(J)$ for the number of unoriented four-cycles in $J$. Under the
hypotheses of Theorem~\ref{thm:forest}, for $4\le k\le n-r$,
\[
 \frac{R_k(G)}{R_k(H)}
 \ \ge\ 1+\frac{2\bigl(c_4(H)-c_4(G)\bigr)}{R_4(H)} .
\]
\end{corollary}
\begin{proof}
Counting closed walks of length four gives
$\tr A^4=nd(2d-1)+8c_4(G)$. The walks that return to the start at step
two contribute $nd^2$, and the other walks with a repeated vertex contribute
$nd(d-1)$. Expanding $\tr(dI-A)^4$, only $\tr A^4$ varies.
Newton's fourth identity now gives
$R_4(G)-R_4(H)=(\tr L_H^4-\tr L_G^4)/4=2(c_4(H)-c_4(G))$.
Apply the ratio comparison.
\end{proof}

\section{Regular graphs of prescribed girth}\label{sec:moore}

Let $d\ge2$ and $g\ge3$ be integers. The Moore bound for the number of vertices in a
$d$-regular graph of girth at least $g$ is
\[
 M(d,g)=
 \begin{cases}
  1+d\sum_{j=0}^{s-1}(d-1)^j & g=2s+1,\\[2pt]
  2\sum_{j=0}^{s-1}(d-1)^j & g=2s.
 \end{cases}
\]
For background see Exoo and Jajcay~\cite{EJ}. Call a component attaining
this bound a \emph{Moore component} for $(d,g)$. Such components need
not exist for given $d,g$. We write $c_g(G)$ for the number of unoriented
cycles of length $g$.

\begin{theorem}\label{thm:moore}
Suppose a Moore component exists for $(d,g)$. Let $H$ be a union of $r\ge1$
such components and let $G$ be any $d$-regular graph of girth at least $g$
on $n=rM(d,g)$ vertices. Then
\[
 R_k(G)\ge R_k(H)\quad(0\le k\le n),\qquad
 \frac{R_{k+1}(G)}{R_{k+1}(H)}\ge
 \frac{R_k(G)}{R_k(H)}\quad(0\le k<n-r).
\]
The counts agree for $k<g$, and
\begin{equation}\label{eq:first}
 R_g(G)-R_g(H)=2\bigl(c_g(H)-c_g(G)\bigr).
\end{equation}
If every component of $G$ attains the bound, the counts agree throughout.
Otherwise the first inequality is strict for $g\le k\le\operatorname{rank}L_G$
and the second for $g-1\le k<n-r$.
\end{theorem}

\begin{proof}
We first determine the common moments, then bound the number of distinct
eigenvalues of the comparator.

\smallskip
\noindent\emph{Closed walks.}
A closed walk of length $j<g$ reduces to the empty walk by deleting immediate
reversals, since a nonempty reduced closed walk contains a cycle. The number
of such reducible walks per starting vertex depends only on $d,j$. Indeed,
they lift to closed walks in the $d$-regular covering tree, and every closed
walk there projects to a reducible walk. At length $g$ the additional walks
are exactly the $2g$ rooted, oriented traversals of each $g$-cycle. Thus the
first $g-1$ adjacency power sums agree, and at order $g$ the difference is
$2g(c_g(G)-c_g(H))$. Passing to $L=dI-A$ multiplies the latter difference
by $(-1)^g$. Newton's identities and \eqref{eq:matrix} give \eqref{eq:first}
and equality for smaller $k$.

\smallskip
\noindent\emph{Spectrum at the bound.}
For a connected component let $A$ denote its adjacency matrix. Define
$F_0(t)=1$, $F_1(t)=t$, $F_2(t)=t^2-d$ and
\[
 F_j(t)=tF_{j-1}(t)-(d-1)F_{j-2}(t)\qquad (j\ge3).
\]
The entries of $F_j(A)$ count walks of length $j$ with no immediate
reversal. The recurrence subtracts the extensions ending in a reversal,
with $d-1$ choices for the penultimate step after a nonempty prefix.
For $2j<g$ two different such paths of length at most $j$ between the
same endpoints would give a shorter cycle. Hence $F_j(A)$ is the matrix
indicating pairs at distance $j$.

If $g=2s+1$, the ball of radius $s$ about any vertex contains exactly
$M(d,g)$ vertices by this path count. At equality,
$\sum_{j=0}^s F_j(A)$ is the all-ones matrix. On the orthogonal complement
of the constants the adjacency eigenvalues therefore satisfy a common
monic equation of degree $s$. Across the union $H$ there are at most
$s$ distinct positive Laplacian eigenvalues.

If $g=2s$, start at an edge and grow two trees to depth $s-1$, avoiding
the initial edge. All their vertices are distinct, since a collision would
give a cycle of length at most $2s-1$. This proves the even bound. At
equality every vertex is within distance $s-1$ of an endpoint of every
edge. In particular, from any fixed vertex all distances are at most $s$,
and no two vertices at distance $s$ are adjacent. Edges within an earlier
distance layer would give an odd cycle of length at most $2s-1$. The
component is therefore bipartite. The matrix
\[
 \sum_{\substack{0\le j\le s-1\\ j\equiv s-1\pmod 2}} F_j(A)
\]
indicates all pairs on the same side if $s-1$ is even and on opposite
sides otherwise. It vanishes on vectors with sum zero on both sides.
The sum and difference of the side indicators span the eigenspaces for
$d$ and $-d$, respectively, by connectivity and bipartiteness.
Every other adjacency eigenvalue thus satisfies a common monic equation
of degree $s-1$. Across $H$ there are at most $s-1$ distinct Laplacian
eigenvalues strictly between $0$ and $2d$.

\smallskip
\noindent\emph{Comparison.}
Apply Theorem~\ref{thm:moment} with $m=g$, $B=2d$. For odd $g$ a lowering
selection requires $s+1$ distinct positive values, and for even $g$ it
requires $s$ distinct interior values. Neither is possible for $H$.
Thus every such union has the same minimizing spectrum. If $G$ has a
larger component, it has fewer than $r$ components and hence larger
Laplacian rank. The strict statements follow from Theorem~\ref{thm:moment}
and positivity of the coefficients up to the rank.
\end{proof}

\begin{corollary}\label{cor:envelope}
Under the hypotheses of Theorem~\ref{thm:moore}, let
$D_k=R_k(G)-R_k(H)$ and $C=c_g(H)-c_g(G)$. For $0\le h\le n-g$,
\[
 0\le D_{g+h}\le 2C\binom{n-g}{h}(2d)^h.
\]
In fact $(h+1)D_{g+h+1}\le 2d(n-g-h)D_{g+h}$ whenever $h<n-g$.
\end{corollary}
\begin{proof}
The two spectra give the pair $(u,x)$ of Theorem~\ref{thm:shift} with
$B=2d$ and $m=g$. Apply \eqref{eq:envelope} with $\Delta_g=2C$.
\end{proof}

There is also a consequence for random forests. Give a rooted forest with
$k$ edges weight $t^k$ for fixed $t>0$ and normalize on each graph separately.
Then the probability of having at least $s$ edges is at least as large in
$G$ as in $H$ for every $s$. Indeed, for $i<s\le j$ we have
$R_i(H)R_j(G)\ge R_i(G)R_j(H)$ by Theorem~\ref{thm:moore}, including the
cases where $R_j(H)=0$. Multiply by $t^{i+j}$ and sum over these pairs
to get the cross-multiplied probability inequality.

\subsection*{Examples}
For $g=3$ one obtains unions of $K_{d+1}$, with no girth restriction beyond
simplicity. The case $g=4$ gives Theorem~\ref{thm:forest}. For $d=3$ and
$g=5$ the Petersen graph attains the bound. On twenty vertices two copies
have $24$ pentagons and the dodecahedral graph has $12$, giving a difference
of $24$ rooted forests with five edges by \eqref{eq:first}.

For $g=6$ the incidence graph of a projective plane of order $q$ has degree
$d=q+1$ and $2(q^2+q+1)=M(d,6)$ vertices. It is bipartite and has no
four-cycle since two points determine one line. Thus the comparison applies
to every union of these incidence graphs, including unions of the Heawood
graph when $q=2$.

\section{A comparison from logarithmic derivatives}\label{sec:fourier}

Davies, Jenssen, Perkins and Roberts~\cite{DJPR} use stability to compare
coefficients of partition functions for regular graphs.
The next argument, independent of Theorem~\ref{thm:moment}, gives a direct
extension of the Fourier method in \cite[\S3]{MM}. It permits arbitrarily
small gaps and requires no fixed power sums. The condition is stable under
products and dilations, as used in Corollary~\ref{cor:products}.

Let $P,Q$ be finite products of factors $1+az$ with $a\ge0$. For $A=P,Q$
and $x>0$ define
\[
 p_A(j;x)=\frac{x^j[z^j]A}{A(x)},\quad
 \mu_A(x)=\frac{xA'(x)}{A(x)},\quad V_A(x)=x\mu_A'(x).
\]
These are the mass function, mean and variance of a sum of independent
Bernoulli variables with parameters $ax/(1+ax)$, one per factor.
Put $D(x)=\log(P(x)/Q(x))$ and $E(x)=xD'(x)=\mu_P(x)-\mu_Q(x)$.

\begin{theorem}\label{thm:transfer}
Fix an integer $s\ge1$. Suppose
\begin{equation}\label{eq:kernel}
 E(x)=\sum_{\nu} c_\nu
  \frac{x^{j_\nu}}{\prod_{\ell=1}^{h_\nu}(1+b_{\nu\ell}x)},\qquad
 c_\nu>0,\quad b_{\nu\ell}\ge0,\quad
 1\le j_\nu\le s,\quad 0\le h_\nu\le s
\end{equation}
is a nonempty finite sum. There exists $V_0(s)$ such that whenever
$\mu_P(x)=k$ is an integer and $V=V_P(x)\ge V_0(s)$,
\[
                 [z^k]P>[z^k]Q.
\]
The cutoff is independent of the degrees, the number of summands and their
weights. For $D(x)\le\log(10\sqrt{1+V})$ we have, with $C_s$ depending only on $s$,
\begin{equation}\label{eq:relative}
 \frac{[z^k]Q}{[z^k]P}
 \le e^{-D(x)}\left(1+C_s\frac{D(x)}{\sqrt V}\right).
\end{equation}
\end{theorem}

We isolate the step that turns a bound on a circle integral into a
comparison of coefficients. Define
\[
 I=\frac1{2\pi}\int_{-\pi}^{\pi}
 \left|\frac{P(xe^{it})}{P(x)}-\frac{Q(xe^{it})}{Q(x)}\right|\,dt.
\]

\begin{lemma}\label{lem:fourier}
Let $D=D(x)>0$, $T>L\ge0$ and $p_P(k;x)\ge 1/T$.
If $T^2 I\le LD$, then
\[
 \frac{[z^k]Q}{[z^k]P}\le e^{-D}(1+LD/T)<1.
\]
If $e^D>T$, the strict coefficient comparison holds without a bound on $I$.
\end{lemma}
\begin{proof}
Integrating the difference against $e^{-ikt}$ gives
$|p_Q(k;x)-p_P(k;x)|\le I$. Divide by $p_P(k;x)$ and use
$[z^k]Q/[z^k]P=e^{-D}p_Q(k;x)/p_P(k;x)$ and $e^D>1+D$.
For the last assertion use $p_Q(k;x)\le1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:transfer}]
Write $D=D(x)>0$. The logarithmic derivative with respect to $\log x$
of each summand of \eqref{eq:kernel} lies between $-s$ and $s$.
Also $E(ux)\ge u^s E(x)$ for $0<u\le1$. Integration gives
\begin{equation}\label{eq:variance}
 E(x)\le sD,\qquad
 |V_P(x)-V_Q(x)|=|xE'(x)|\le s E(x)\le s^2D .
\end{equation}

\subsection*{Mass at the mean}
Write $p_j=p_P(j;x)$. Log concavity and linear interpolation of $\log p_j$
on its support give $\log p_k\ge\sum_j p_j\log p_j$ by Jensen's inequality.
Compare $p_j$ with the probability on $\mathbb Z$ proportional to
$\exp(-(j-k)^2/(2(1+V)))$. Nonnegativity of relative entropy gives
\[
 -\sum_j p_j\log p_j\le\tfrac12+\log(1+\sqrt{2\pi(1+V)}),
\]
where we used an integral bound for the sum of a decreasing Gaussian
on each side of its mode. In particular $p_k\ge1/(10\sqrt{1+V})$.
Put $T=10\sqrt{1+V}$. Lemma~\ref{lem:fourier} settles the case $e^D>T$.
In the remaining case \eqref{eq:variance}
implies $V_Q(x)\ge V/2$ and $|\mu_Q(x)-k|\le sD=O_s(\log V)$
for sufficiently large $V$.

\subsection*{The circle away from the negative axis}
Set $U_A(w)=w^{-k}A(xw)/A(x)$ for $A=P,Q$. On the unit circle
\begin{equation}\label{eq:decay}
 |U_A(e^{it})|\le\exp\{-2V_A(x)\sin^2(t/2)\}.
\end{equation}
This follows by multiplying $|1-p+pe^{it}|^2=1-4p(1-p)\sin^2(t/2)$
over the Bernoulli parameters. Continue $D$ analytically off the nonpositive
real axis using the principal logarithm of each factor. There
\[
  U_P(w)=U_Q(w)\exp\{D(xw)-D\}.
\]
For any complex $u$, $|e^u-1|\le |u|\max(1,e^{\Re u})$ by integration.
Thus the absolute difference is bounded by
\begin{equation}\label{eq:both}
 |U_P(w)-U_Q(w)|\le |D(xw)-D|\max\{|U_P(w)|,|U_Q(w)|\}.
\end{equation}
For $y\ge0$ we have $|1+ye^{it}|\ge(1+y)|\cos(t/2)|$.
Fix $\delta=1/8$. On the arc $|t|\le\pi$ with $|1+e^{it}|\ge\delta/2$,
integrating $iE(xe^{iu})$ from $u=0$ to $u=t$ gives
$|D(xe^{it})-D|\le (4/\delta)^s |t|E(x)$.
By \eqref{eq:variance}--\eqref{eq:both}, the integral of the absolute
difference over this arc is at most
$C_s D\int_{\mathbb R}|t|e^{-Vt^2/\pi^2}\,dt=O_s(D/V)$.

\subsection*{The remaining arc}
A bound independent of $D$ here could exceed the entire coefficient gap.
We keep the factor $D$ by a maximum modulus argument. For $|1+w|\le\delta$
write $w=\exp(h+it)$ with $|t|\le\pi$. Then $|h|\le1/6$ and
$\sin^2(t/2)\ge1/2$. For real $u$, each Bernoulli variance at $xe^u$
lies between $e^{-|u|}$ and $e^{|u|}$ times its value at $x$, directly
from $ax/(1+ax)^2$. Taylor's formula in $h$ and \eqref{eq:decay} applied
at $xe^h$ imply
\[
 \log |U_A(w)|\le |h|\,|\mu_A(x)-k|
  +\tfrac12 h^2e^{|h|}V_A(x)-e^{-|h|}V_A(x)\le -V/4
\]
for sufficiently large $V$, with zeros understood by continuity.

For nonreal $w$ in this disk, integration along the ray from zero gives
\[
 |D(xw)|\le|\cos(t/2)|^{-s}D(xe^h)
       \le C_s|\Im w|^{-s}D .
\]
The first inequality follows term by term in \eqref{eq:kernel}. For the
second, use $xD'(x)\le sD(x)$ and
$|\Im w|\le2|w|\,|\cos(t/2)|$. On $|1+w|=\delta$ we have
$|(1+w)^2-\delta^2|=2\delta|\Im w|$. Hence the function
\[
 ((1+w)^2-\delta^2)^s\bigl(U_P(w)-U_Q(w)\bigr)
\]
is bounded by $C_s D e^{-V/4}$ on the boundary by \eqref{eq:both} and
continuity. It is analytic throughout the disk, which excludes zero.
The maximum modulus principle and
$|(1+w)^2-\delta^2|\ge3\delta^2/4$ for $|1+w|\le\delta/2$
give the same bound, with a different constant, for $|U_P-U_Q|$ on
the remaining arc.

Since $|w^{-k}|=1$ on the circle, the two estimates give $I\le C_sD/V$.
For $V\ge1$ this implies $T^2 I\le LD$ with $L=200C_s$. Taking $V$
sufficiently large makes $T>L$. Lemma~\ref{lem:fourier} gives strict
comparison and, upon changing the constant, \eqref{eq:relative}.
\end{proof}

Using only $p_Q(k;x)\le1$ in the coefficient identity gives a factor
$10\sqrt{1+V}$ multiplying $e^{-D}$. In \eqref{eq:relative} the excess
over one is bounded by $C_sD/\sqrt V$. This is why the comparison still
works when the logarithmic gap $D$ is arbitrarily small.

\section{Examples of the analytic criterion}\label{sec:link}

\subsection*{Rooted forests revisited}
Use the eigenvalues $\lambda_i$ of $L_G/d$ and $\theta_i$ of $L_H/d$
in Theorem~\ref{thm:moore}. Put $P=P_\lambda$, $Q=P_\theta$, so coefficients
of order $k$ are scaled by $d^{-k}$. Choose a list $T$ of $g$ nodes in
$[0,2]$ containing the support of $\theta$. For odd $g=2s+1$ take zero
and $s$ pairs of equal positive nodes. For even $g=2s$ take zero, two
and $s-1$ pairs of equal interior nodes. The spectral bounds in the proof
of Theorem~\ref{thm:moore} allow both choices, with extra pairs added as
needed. Set
\[
 \omega(t)=(-1)^{g+1}\prod_{a\in T}(t-a)\ge0\qquad (0\le t\le2).
\]
For $f_x(t)=xt/(1+xt)$ there is a polynomial $p_x$ of degree less than $g$
satisfying
\[
 f_x(t)-p_x(t)=
 \frac{x^g\omega(t)}{(1+xt)\prod_{a\in T}(1+xa)}.
\]
Indeed, subtracting the right side from $f_x(t)$ cancels its pole at
$t=-1/x$. The sums of $p_x$ over the two spectra agree by the moment
equalities, and the error vanishes at every $\theta_i$. Consequently
\[
 E(x)=\sum_{i=1}^n
 \frac{\omega(\lambda_i)x^g}{(1+\lambda_i x)\prod_{a\in T}(1+xa)}.
\]
For example, at $g=4$ we take $T=(0,1,1,2)$ and obtain
$\omega(t)=t(t-1)^2(2-t)$.

If every summand vanishes, both spectra are supported on the distinct nodes
of $T$ and their multiplicities agree by the Vandermonde system for moments
of orders $0,\ldots,g-1$. Otherwise, discarding zero terms and the factor
for $a=0$ gives \eqref{eq:kernel} with $s$ there equal to $g$. Thus
Theorem~\ref{thm:transfer} gives a second proof of strict comparison at
sufficiently large variance, uniformly in $d$ and $r$ for each fixed girth.

\subsection*{A reversal at small variance}
Even if the quotient $P/Q$ is strictly increasing on the positive axis,
individual coefficients can be ordered the other way. Take
\[
 P=(1+2z)^2(1+8z)(1+11z),\qquad
 Q=(1+z)(1+4z)(1+6z)(1+12z).
\]
Direct expansion gives $P-Q=2z^2-4z^3+64z^4$ and
\[
 P'Q-PQ'=4z+34z^2+72z^3+2888z^4+20096z^5+28800z^6 .
\]
Thus $E(x)=x(P'Q-PQ')(x)/(P(x)Q(x))$ satisfies \eqref{eq:kernel} with
$s=8$, yet $[z^3]P=428<432=[z^3]Q$. The saddle for $P$ at $k=3$
has variance at most one, since there are four Bernoulli variables.

\subsection*{Products with independently scaled factors}
There is a useful way to apply Theorem~\ref{thm:transfer} using only
inequalities on the positive real axis. It requires no common moments.

\begin{corollary}\label{cor:products}
Fix a finite family of pairs $(P_i,Q_i)$ of products of factors $1+az$
with $a\ge0$. Suppose $(P_i/Q_i)'(x)>0$ for all $x>0$ and all $i$.
Form the products
\[
 P(z)=A(z)\prod_{j=1}^N P_{i_j}(t_jz),\qquad
 Q(z)=A(z)\prod_{j=1}^N Q_{i_j}(t_jz),
\]
where $N\ge1$, the indices may repeat, $t_j>0$ and $A$ is any product
of factors $1+az$ with $a\ge0$. There is a constant $V_*$ depending only
on the fixed family such that $[z^k]P>[z^k]Q$ whenever $\mu_P(x)=k\in\mathbb Z$
and $V_P(x)\ge V_*$. If each $W_i=P_i'Q_i-P_iQ_i'$ has nonnegative
coefficients and $\deg P_i,\deg Q_i\le b$, one may take $V_*=V_0(2b)$.
\end{corollary}

\begin{proof}
Write $W_i(z)=z^a F(z)$ with $F(0)\ne0$. By assumption $F$ is positive
on $[0,\infty)$ and has positive leading coefficient. Hence there is an
integer $L\ge0$ for which $(1+z)^L F(z)$ has positive coefficients.
This is the two-variable case of P\'olya's theorem applied to the
homogenization of $F$ (see~\cite{PR}).

For completeness, if $F(z)=\sum_{\ell=0}^h f_\ell z^\ell$, put $M=L+h$.
With $(u)_j=u(u-1)\cdots(u-j+1)$, $(u)_0=1$, we have
\[
 \frac{[z^k](1+z)^L F(z)}{\binom Mk}
 =\sum_{\ell=0}^h f_\ell\frac{(k)_\ell(M-k)_{h-\ell}}{(M)_h}
 =\sum_{\ell=0}^h f_\ell u^\ell(1-u)^{h-\ell}+O_F(M^{-1}),
 \qquad u=k/M .
\]
The error is uniform for $0\le k\le M$ by expanding the falling factorials.
The last polynomial has a positive minimum on $[0,1]$, proving the claim.

Now multiply numerator and denominator in
$xW_i(x)/(P_i(x)Q_i(x))$ by $(1+x)^L$. This gives \eqref{eq:kernel}
for the pair with a bound depending only on $i$. Substituting $t_jx$
preserves the bound. Logarithmic derivatives add and the common factor
$A$ cancels, so the maximum of the finitely many bounds works for $P,Q$.
When the coefficients of $W_i$ are nonnegative we can use $L=0$ and
both degrees in \eqref{eq:kernel} are at most $2b$.
\end{proof}

In particular, an arbitrary number of copies of the preceding example,
each at its own positive scale, has no coefficient reversal at any saddle
of variance at least $V_0(8)$, even after inclusion of a common factor.

\subsection*{Formal verification}
The \href{https://github.com/cosecantai/square-root-barrier}{Lean 4 development}
proves the coefficient and ratio bounds, including strictness on the stated
support, the expansion \eqref{eq:shift}, the determinant bound of
Theorem~\ref{thm:forest}, the spectral comparison in Theorem~\ref{thm:moore}
and the Fourier step in Lemma~\ref{lem:fourier}. The proofs of
Corollary~\ref{cor:bernoulli}, the matrix--forest identity, the structure of
Moore components and the uniform estimates in Theorem~\ref{thm:transfer}
are given on paper.

\subsection*{Use of AI tools}
The proof strategy we extend in Section~\ref{sec:fourier} was proposed by
cosecant.ai, an AI research agent, which produced the proof of the upper
matching theorem~\cite{MM}. The agent cosecant.ai is a product of Coresource
AI, Inc., with which the authors are affiliated.

\end{document}